\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.08in,textheight=8.62in,headheight=15pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz,titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{18364B}
\definecolor{accent}{HTML}{006D68}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Uniform Tour Covers of Cubic Graphs and Laminar Four-Edge Cuts},
 pdfauthor={James Kurz},pdfsubject={Graph theory and combinatorial optimization},
 pdfkeywords={cubic graphs, tour covers, perfect matchings, four-edge cuts}}
\titleformat{\section}{\large\bfseries\sffamily\color{ink}}{\textcolor{accent}{\thesection}}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\sffamily\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .5ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .4ex}{.8ex}
\makeatletter
\def\ps@note{\def\@oddhead{\small\sffamily\color{ink}James Kurz\hfil Uniform tour covers of cubic graphs}%
\def\@oddfoot{\hfil\small\sffamily\color{ink}\thepage}\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newtheorem*{a2}{Theorem A2}
\newtheorem*{hardness}{Theorem H}
\newtheorem*{cover}{Theorem U$^+$}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U^+}
\newcommand{\one}{\mathbf 1}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\rule{.125\textwidth}{2.2pt}}\par\vspace{9pt}
\noindent{\fontsize{22}{25}\selectfont\bfseries\color{ink}Uniform Tour Covers of Cubic Graphs\\
and Laminar Four-Edge Cuts\par}
\vspace{12pt}
\noindent{\large James Kurz}\quad{\small Independent Researcher}\par
\noindent{\small\href{mailto:james.kurz@gmail.com}{james.kurz@gmail.com}\quad
\href{https://orcid.org/0009-0005-1784-7675}{ORCID 0009-0005-1784-7675}\quad
\href{https://doi.org/10.5281/zenodo.25736463}{doi:10.5281/zenodo.25736463}\hfill
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\par
\vspace{11pt}
\noindent\textcolor{ink}{\rule{\textwidth}{.45pt}}\par
\begin{abstract}
To build a tour of a connected bridgeless cubic graph, take a spanning
collection of disjoint cycles and double the edges of a tree joining them. How evenly can
we spread the cost of the doubled edges?
We obtain maximum expected edge multiplicity $14/15$, or $8/9$ in the
bipartite case, for three-edge-connected cubic graphs whose nontrivial
four-edge cuts are laminar in each factor of the three-cut decomposition.
This includes infinitely many non-Hamiltonian bipartite graphs.
For a prescribed laminar family of four-edge cuts with connected shores,
the algorithm constructs a distribution on perfect matchings with marginals
$1/3$ in which no matching contains any cut in the family.
Optimizing a linear function over the same matchings is NP-hard even
when the prescribed shores are vertex-disjoint squares.
Two crossing cuts already rule out such a uniform law on the Wagner graph,
which has eight vertices. The smallest bipartite obstruction has fourteen.
\end{abstract}
\section{The cost of joining cycles}

Suppose the edges of a network will be priced tomorrow. Today we want to
choose a distribution on closed walks that visit every vertex. If no edge is
traversed more than $\alpha$ times in expectation, then for \emph{every}
nonnegative price vector $c$ the expected bill is at most $\alpha\sum_e c_e$.
In particular, once prices are known we can take the cheapest walk in the
support. The same distribution works for every choice of prices.

Formally, a \emph{tour} of $G=(V,E)$ is a connected spanning multigraph
on its edges with all degrees even. Write $m_T(e)$ for the multiplicity of
$e$ in $T$. An \emph{$\alpha$-uniform tour cover} is a finite probability
distribution satisfying
\[
                   \mathbb E\,m_T(e)\leq\alpha\qquad(e\in E).
\]
We use the convention of Haddadan, Newman and Ravi~\cite{hnr}. The
loads may differ. The single number $\alpha$ bounds every one of them.

In a cubic graph the complement of a perfect matching $P$ is a 2-factor
$F$, a disjoint union of cycles spanning the vertices. Pay once for $F$.
Contract its cycles, choose a spanning tree of the resulting graph, and pay
twice for the tree. Now consider a cut of size four. If $P$ takes all four
edges, none of the cycles crosses the cut. The tree must cross, and every
edge it uses will be paid for twice. Our way of controlling this expense is
to exclude that event throughout the support of the matching distribution.

\subsection{Cuts and covers}

Graphs are finite and simple unless multigraphs are specified. For
$\varnothing\ne S\subsetneq V$, let $\delta(S)$ be the edges with exactly
one end in $S$ and put $d(S)=|\delta(S)|$. A $k$-cut has size $k$.
Its two \emph{shores} are $S$ and $V\setminus S$. Two cuts cross if all
four intersections of their shores are nonempty. A family is \emph{laminar}
if no two cross. Equivalently, orient each cut by choosing the shore missing a
fixed root. The chosen sets are disjoint or nested.

Since $3|S|=2|E(S)|+d(S)$ in a cubic graph, a 3-cut has odd shores
and a 4-cut has even shores. Call these cuts \emph{nontrivial} when both
shores have size at least three and four, respectively. A matching
\emph{saturates} a cut if it contains the cut, and \emph{avoids} it
otherwise. Equivalently, the complementary 2-factor \emph{covers} the cut
by meeting it. A two-vertex shore of a 4-cut spans an edge, so the cut
contains two edges incident with the same vertex and cannot be saturated.

Split a three-edge-connected cubic graph at each nontrivial 3-cut, keeping
both graphs obtained by contracting one shore to a vertex and deleting
loops. Call the final pieces \emph{factors}. Write $\UU$ for the class in
which, \emph{within each factor}, the nontrivial 4-cuts are laminar.

\begin{cover}
Every $G\in\UU$ has a $14/15$-uniform tour cover. If $G$ is bipartite
it has an $8/9$-uniform tour cover. Recognition and construction of the
covers take deterministic polynomial time.
\end{cover}

\subsection{Benchmarks and the matching problem}

The vector $x=\tfrac23\one_E$ satisfies the subtour constraints. Its degree
at every vertex is two and every cut has value at least two. Thus scaling
$x$ by $4/3$ gives the target $8/9$ of \cite[Conjecture~2]{hnr}. This
viewpoint connects the problem with work on structured subtour points by
Boyd and Carr~\cite{bc}.
Haddadan, Newman and Ravi~\cite[Theorems~1 and~7]{hnr} obtain $18/19$
in general and $12/13$ for bipartite graphs.
Haddadan and Newman~\cite[Theorem~1.5 and Proposition~1.6]{hn} give
$(17/12)x$, hence $17/18$ in general. See also
Haddadan's dissertation~\cite[Chapter~4]{thesis}.
For Hamiltonian supports, Boyd and Seb\H{o}~\cite{bs} give
$(9/7)x$, or $6/7$. Haddadan and Newman improve this to
$(87/68)x$, or $29/34$, already
below $8/9$. This is why the non-Hamiltonian examples in
Section~\ref{sec:horton} matter.

Kaiser and \v{S}krekovski~\cite{ks} showed that every bridgeless cubic
graph has a 2-factor covering all 3- and 4-cuts with connected shores. Boyd, Iwata and
Takazawa~\cite{bit} gave a polynomial algorithm and also solved the weighted
problem for 3-cuts alone. In a three-edge-connected graph, contracting
the cycles of such a factor gives edge-connectivity at least five~\cite{hnr}. To share the cost evenly we ask for a
\emph{law}, meaning a probability distribution on perfect matchings, with
\[
           \Pr(e\in P)=1/3\quad(e\in E),
           \qquad \Pr(C\subseteq P)=0\quad(C\in\LL).
\]
Here $\LL$ specifies the 4-cuts to avoid. The marginal condition already
handles all 3-cuts.

Theorem A2 below comes from the second version of the author's
monograph~\cite{kurz}, \texttt{hexagon:2612.10617}, where it is the theorem
on laminar 4-cut avoidance. The proof there, including its polynomial
algorithm, treats the cuts one at a time by induction. Here we treat them all
at once and give explicit bounds on the support and the bit lengths.
Theorem H explains why an algorithm
that optimizes over all avoiding matchings would be a much stronger result.
Theorem U$^+$ then uses the law on separate factors. The last section
shows where a uniform law can fail on small graphs.

\section{A simultaneous construction for laminar cuts}\label{sec:a2}

\begin{a2}[Laminar 4-cut avoidance {\cite{kurz}}]
Let $J$ be a bridgeless cubic multigraph and $\LL$ a laminar family of
4-cuts with connected shores. In deterministic polynomial time one can
construct a law on perfect matchings with marginals $1/3$ such that
every support matching meets every $C\in\LL$ in zero or two edges.
The support size and the bit lengths of the weights are polynomial in
$n=|V(J)|$.
\end{a2}

Each opening left by a cut can be closed in three ways. Each choice
forces one probability to vanish. We will use these zeros to make the
laws on the two sides agree, simultaneously at all cuts.

\subsection{Closing a shore}

A bridgeless cubic multigraph is automatically loopless. A loop would
leave just one other incidence at its vertex, making that edge a bridge.
Parallel edges are allowed and retain their individual labels.
If $\LL$ is empty, the conclusion follows directly from the matching
decomposition below, also for disconnected $J$. Otherwise $J$ is connected.

Let $C=\delta(A)$ with other shore $B$. To \emph{close} $A$, replace
$B$ by two vertices joined by a link. Partition the four edges of $C$
into two pairs and attach each pair to its own new vertex. There are
three pairings. The result is cubic and loopless, even if two reattached
edges now form a digon. Every cut keeping the link ends together lifts to
a cut of $J$. A cut separating them contains the link. If it contained
nothing else, the two pairs would have their ends in separate nonempty
parts of $A$ with no edge between the parts, contrary to connectivity.
Thus the closure is bridgeless.

Any smaller shore $A'\subsetneq A$ in the family retains all four boundary
labels. An edge in both boundaries simply acquires a new end outside
$A'$. The outer shore of $A'$ stays connected, since the connected set
$B$ has been replaced by a connected pair carrying all its attachments.
Nesting and disjointness are preserved. The same assertions hold with the
roles of $A$ and $B$ reversed.

Root the family as in Section~1. Make the chosen shores and $V(J)$ the
nodes of a tree, with each proper shore attached to its least strict
superset. The \emph{core} of a node is its set minus its children. At a
node $t$, the branches of the tree prescribe disjoint shores to replace
by links, one for each incident tree edge. This gives a \emph{closed
torso}. An original edge between two replaced shores joins two link
ends. In particular the definition works even for an empty core.
Successive closure, by the preceding argument, shows that every tuple
of local pairings gives a bridgeless cubic multigraph.

On each closed torso $H$ use the vector $x=\tfrac13\one_{E(H)}$.
Its degree equations hold. For odd $S$, the cut $d_H(S)$ is odd and
cannot be one, so $x(\delta_H(S))\ge1$. Edmonds' perfect matching
polytope theorem~\cite{edmonds} now gives a law with these marginals.
Fix one law per closure using the deterministic rule in Section~\ref{sec:algorithm}.

\subsection{Seven traces and three numbers}

The \emph{trace} at $C$ is the set of its edge labels selected by the
matching. If the link is selected the trace is empty. Otherwise one edge
is selected from each attached pair. Write $a_{ij}$ for the probability of
trace $\{e_i,e_j\}$, where $C=\{e_1,e_2,e_3,e_4\}$ in a common order
on both sides.

Add the marginals of $e_1,e_2$ and subtract those of $e_3,e_4$.
The result is $2(a_{12}-a_{34})=0$. Repeating this calculation gives
\[
     p_1=a_{12}=a_{34},\qquad p_2=a_{13}=a_{24},\qquad
     p_3=a_{14}=a_{23}.
\]
The marginal of $e_1$ is the sum of these three numbers. Consequently
\begin{equation}\label{eq:triangle}
     p\in\Delta=\{p\ge0:p_1+p_2+p_3=1/3\},\qquad
     \Pr(\varnothing)=1-2\textstyle\sum_i p_i=1/3 .
\end{equation}
Thus $p$ determines all seven probabilities. Closing with pairing $12|34$
forces $p_1=0$, since the two edges at the same new vertex cannot both
be used. In general, choosing pairing $i$ forces $p_i=0$.

\subsection{All cuts at once}

For every node $t$ let $\mathcal K_t$ consist of the $3^{\deg(t)}$ ways
to close its torso. For $\kappa\in\prod_t\mathcal K_t$ put
\[
 q(\kappa)=\bigl(p_C^{\rm in}(\kappa)-p_C^{\rm out}(\kappa)\bigr)_{C\in\LL},
 \qquad Q=\{q(\kappa):\kappa\in\textstyle\prod_t\mathcal K_t\}.
\]
The inner vector comes from the child at that tree edge and the outer
vector from its parent. A mixture on tuples with mean difference zero
gives consistent local laws by taking its marginal at each node.
Conversely, given consistent mixtures at the nodes, their product gives
a mixture of tuples with mean zero. It suffices to prove $0\in\conv Q$.

Suppose otherwise. Strict separation gives a vector
$\lambda=(\lambda_C)_{C\in\LL}$ with $\langle\lambda,q\rangle>0$
for every $q\in Q$. At a fixed cut let $a\le b\le c$ be the three
entries of $\lambda_C$. On the inner side choose the pairing indexed by
a largest entry. On the outer side choose one indexed by a smallest
entry. By~\eqref{eq:triangle}, whatever the resulting local laws,
\begin{equation}\label{eq:median}
       \lambda_C\cdot p_C^{\rm in}\ \le\ b/3\
                  \le\ \lambda_C\cdot p_C^{\rm out}.
\end{equation}
Ties may be broken by label order. The choices concern different
incidences of tree edges and can all be made simultaneously. Although
one pairing can affect several trace laws at a node, it cannot undo a
forced zero at another link. Summing~\eqref{eq:median} contradicts strict
separation.

\lead{Gluing.}
Discard the auxiliary links, keeping the selected original labels at each
node. Across a tree edge, group both lists of weighted outcomes by trace.
Each group has the same total mass on the two sides. Within a group,
couple the first remaining outcomes with mass equal to the smaller of their
two remaining weights, subtract that mass and repeat. This is the
north-west corner rule. It preserves both laws, including their traces at
all other cuts. Merge nodes along tree edges until only one remains.

An original edge has a copy at every node on the path between the cores
containing its ends. Agreement of traces makes all these copies agree.
Identifying them leaves each original vertex matched exactly once, with
each edge still present with probability $1/3$. This proves existence.

\subsection{Finding the mixture in polynomial time}\label{sec:algorithm}

For any rational $\lambda$, the rule in~\eqref{eq:median} returns a tuple with $\langle\lambda,q\rangle\le0$. We use it to find a short list of columns witnessing consistency.

\lead{Local computations.}
There are $O(n)$ nodes by laminarity. The torso at $t$ has
$|\operatorname{core}(t)|+2\deg(t)$ vertices, so their total number over
one tuple is $n+4|\LL|$. Let $m_t$ denote the number of edges at $t$.
Use Padberg--Rao odd-cut separation~\cite{pr} and the constructive
decomposition theorem of Gr\"otschel, Lov\'asz and Schrijver
\cite[Theorem~6.5.11]{gls} with fixed tie breaking. We obtain at most $m_t+1$ affinely independent matching vectors.

Adjoin a row of ones to these columns and take a nonsingular square
minor of full column rank $r_t$. Cramer's rule gives a common denominator
$D_t$ equal to three times its absolute determinant, with
$D_t\le 3r_t^{r_t/2}$ by Hadamard's inequality.
In particular, for one tuple the product $\prod_t D_t$ clears the
\emph{whole} vector $q$. Its bit length is $O(n\log n)$ because
$\sum_t r_t=O(n)$. Choose a computable upper bound $\varphi$ on that
length using the displayed estimates. This uniform row bound will also
control the size of separating vectors.

\lead{Collecting columns.}
Put $d=3|\LL|$ and assume $d>0$. Consider the infeasible system
\begin{equation}\label{eq:dual}
                   \langle\lambda,q\rangle\ge1\qquad(q\in Q).
\end{equation}
At the $k$th ellipsoid centre $\lambda^{(k)}$, use~\eqref{eq:median}
and the local computations to obtain $q^{(k)}$. Store its tuple and
laws. If $q^{(k)}=0$, stop immediately and use this tuple alone.
Otherwise cut through the centre, retaining the side
$\langle\lambda-\lambda^{(k)},q^{(k)}\rangle\ge0$. This side contains
every point satisfying the inequality just collected.

If any collected subsystem is
feasible, it has a solution $\lambda_0$ of norm at most
\[
                B= d\,d!\,2^{d\varphi}.
\]
Indeed, retain independent columns spanning the column space of its
constraint matrix and set the other variables to zero. This preserves all
attainable left sides and makes the feasible polyhedron pointed, so it
has a vertex. Clear each active row by its own denominator. The resulting
integer entries, including the right side, are bounded by $2^\varphi$.
Cramer's rule on a full-rank active subsystem gives the stated bound,
independently of the number of rows.

Start with the ball of radius $R=2B+1$ about zero. Since every coordinate
of $q$ has magnitude at most $1/3$, a feasible subsystem would contain
the ball of radius $1/\sqrt d$ about $2\lambda_0$ inside the initial ball.
Indeed for $\|u\|_2\le1/\sqrt d$,
\[
          \langle 2\lambda_0+u,q\rangle\ge 2-\|u\|_2\sqrt d/3>1
\]
on every collected row. Every update retains this whole ball if the
final subsystem is feasible. The rational ellipsoid method~\cite{gls}
reduces the volume below that of such a ball in
$O(d^2\log(R\sqrt d))$ iterations, using polynomial precision.
Hence the collected rows alone are infeasible.

\lead{Recovering probabilities.}
By separation, the collected columns contain zero in their convex hull.
Solve the explicit rational linear program
\[
      \sum_k\alpha_k q^{(k)}=0,\qquad \sum_k\alpha_k=1,\qquad \alpha_k\ge0.
\]
A basic solution has at most $d+1$ positive entries and a polynomial-bit
common denominator $D_\alpha$. For each node mix its local laws with
these weights. Take $D$ to be the least common multiple of the products
$D_\alpha D_{t,k}$ over active nodes and tuples, where $D_{t,k}$ is the
local denominator. There are $O(n^2)$ products of polynomial bit length,
so $D$ also has polynomial bit length. The coupling uses only minima and
subtraction. Every mass remains a multiple of $1/D$, and each allocation
exhausts at least one list entry. Supports therefore add at each merge.
One tuple contributes at most $\sum_t(m_t+1)=O(n)$ entries, and at most
$d+1=O(n)$ tuples are active, so the final support is $O(n^2)$. This proves Theorem A2.\hfill$\square$

\section{The cost of optimizing over the support}\label{sec:hard}

Boyd, Iwata and Takazawa~\cite[Section~1]{bit} noted that the complexity of
finding a minimum-weight 2-factor covering all 3- and 4-cuts was not known.
We show that the problem is hard even when the nontrivial 4-cuts are the
boundaries of squares that partition the vertices.

\begin{hardness}
Finding a minimum-cost 2-factor covering every 3- and 4-cut is NP-hard
for nonnegative integer costs on simple bipartite three-edge-connected
cubic graphs with no nontrivial 3-cuts. This holds even when the
nontrivial 4-cuts have pairwise vertex-disjoint 4-cycle shores.
\end{hardness}

\begin{proof}
Start with a nonempty simple instance $H$ of maximum independent set.
Form $H'=H\vee K_3$. The three new vertices are adjacent to one another
and to every old vertex. Deleting any two vertices leaves a universal
vertex, so $H'$ is 3-connected. Any independent set containing a new
vertex has size one. Thus $\alpha(H')=\alpha(H)$.

\lead{From vertices to cycles.}
For each $v\in V(H')$ take a cycle $Z_v$ of length $2\deg_{H'}(v)\ge6$.
Mark edges alternately \emph{off} and \emph{on}, assigning the off edges
bijectively to the edges incident with $v$. Orient each cycle consistently and color it so every off edge runs $0\to1$.
For $uv\in E(H')$, let $ab$ and $cd$ be its assigned off edges in that
order along $Z_u$ and $Z_v$. Add the connectors $ad$ and $bc$.
Here $a,c$ have color $0$ and $b,d$ have color $1$. Both connectors
respect the coloring. Every vertex receives exactly one connector, giving
a simple bipartite cubic graph $J$ on $4|E(H')|$ vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
\foreach \x/\leftname/\rightname/\cycle in {0/a/b/u,5/d/c/v}{
  \draw[ink] (\x,-.68)--(\x,.68);
  \draw[accent,very thick] (\x,.68)--(\x,1.24) (\x,-.68)--(\x,-1.24);
  \node[font=\small] at (\x,1.52) {$Z_{\cycle}$};
}
\draw[ink,dashed] (0,.68)--(5,.68) (0,-.68)--(5,-.68);
\foreach \x/\y/\lab/\col/\pos in {0/.68/a/ink/left,0/-.68/b/white/left,5/.68/d/white/right,5/-.68/c/ink/right}{
 \draw[ink,fill=\col] (\x,\y) circle (2.5pt) node[\pos=3pt] {$\lab$};
}
\node[font=\small] at (2.5,0) {$S_{uv}$};
\node[font=\small] at (2.5,.96) {connector};
\node[font=\small] at (-.5,0) {off};
\node[font=\small] at (5.5,0) {off};
\node[accent,font=\small] at (-.51,1.09) {on};
\node[accent,font=\small] at (5.51,1.09) {on};
\end{tikzpicture}
\caption{The square for $uv$. The four short outside edges form its cut.
The cut is saturated precisely when a connector-free matching chooses
the on edges at both $u$ and $v$.}\label{fig:square}
\end{figure}

\lead{All small cuts.}
Let $d_J(S)\le4$ and let $k$ count the cycles $Z_v$ meeting both shores.
Each contributes at least two edges, so $k\le2$.

If $k=0$, the shore consists of whole cycles. Each crossing edge of
$H'$ contributes two connectors, giving at least six cut edges.

If $k=1$, say at $Z_v$, then $H'-v$ is 2-connected. Whole cycles on
both sides would contribute at least four connectors in addition to the
two cycle edges. After complementing $S$ if necessary, $S$ lies in $Z_v$.
Every vertex in $S$ sends a connector outside it, so $2+|S|\le4$.
This gives only a singleton or two adjacent vertices.

If $k=2$, say at $Z_u,Z_v$, no connector crosses the cut.
Since $H'-\{u,v\}$ is connected, we may take $S\subseteq Z_u\cup Z_v$.
Every connector with an end in $S$ has both ends there. Consequently
$uv\in E(H')$, and $S$ is either the ends of one connector or the square
$S_{uv}=\{a,b,c,d\}$ of Figure~\ref{fig:square}. Conversely, each such
square has boundary size four and its complement has at least twenty
vertices.

This proves the connectivity assertions and classifies every nontrivial
4-cut. The square shores are pairwise vertex-disjoint, so the cuts are
laminar. The cuts themselves are not disjoint, because consecutive squares
along a cycle share an on edge in their boundaries.

\lead{Encoding an independent set.}
Use the complementary perfect matching $P=E(J)\setminus F$. Trivial cuts
are automatically covered by $F$. A matching using no connector chooses
all on or all off edges of each $Z_v$. The four distinct edges leaving
$S_{uv}$ are on edges, two on each cycle. Thus $P$ avoids all the required
cuts precisely when the vertices whose cycles are on form an independent
set of $H'$.

Put $h=|V(H')|$ and $M=h+1=|V(H')|+1$. Give one marked on edge per cycle
weight $1$, all other cycle edges weight $0$, and every connector weight
$-M$. A matching using even one connector has weight at most $h-M=-1$.
The all-off matching is feasible with weight zero. The maximum feasible
weight is therefore $\alpha(H)$.

Finally, use costs $c(e)=w(e)+M\in\{0,M,M+1\}$. Every 2-factor has
constant cardinality $|F|=|V(J)|$, so
\[
 c(F)=w(E(J))+M|V(J)|-w(P)
     =\tfrac12 M|V(J)|+h-w(P).
\]
The minimum recovers $\alpha(H)$, with polynomial construction size and
integer costs. Adding one to every cost also gives strictly positive costs.
\end{proof}

\lead{What the reduction establishes.}
By the equivalence of strong separation and optimization for rational
polytopes~\cite{gls}, the convex hull of avoiding perfect matchings has
no polynomial-time separation algorithm unless $\mathrm P=\mathrm{NP}$,
even on these instances. Theorem A2 constructs a decomposition at one
specific point of this polytope.

\lead{Relation to square-free 2-factors.}
On the graphs $J$ the problem is one about short cycles. A 2-factor misses
the cut $\delta(S_{uv})$ exactly when the square on $S_{uv}$ is one of its
components, and $J$ has no other squares. Hardness results of this kind
were known. Boyd, Iwata and Takazawa~\cite{bit} credit
Vornberger~\cite{vorn} with NP-hardness of finding a minimum-weight
triangle- and square-free 2-factor in cubic graphs. B\'erczi and
Kobayashi~\cite[Theorem~5.2]{bk} prove hardness of the weighted square-free
problem on cubic bipartite planar graphs, also by reduction from
independent set. Each edge gadget in their graphs contains three squares in
a row, so the corresponding 4-cuts cross. The classification of small
cuts above is what gives three-edge-connectivity and laminarity.

For Vornberger's work we rely on the account in~\cite{bit}. We have not
inspected that preprint, or his German thesis of the same
year~\cite{vornthesis}, in full. We know of no earlier proof of NP-hardness
for the weighted 2-factor problem with laminar four-edge-cut avoidance.

\section{From matching laws to tours}\label{sec:tours}

We now work in a three-edge-connected cubic graph $G$. Every shore of a
3- or 4-cut is connected, since two components would contribute at
least six boundary edges. From now on we call a law \emph{avoiding}
if it has marginals $1/3$ and avoids every nontrivial 4-cut.

\subsection{Splitting at three edges}

Two 3-cuts cannot cross. Otherwise the four regions of their shores
have alternating parities around the crossing, because both shores of
each cut are odd. The opposite pair of even regions has total boundary
at least eight. For either opposite pair the sum is at most six, by cut
submodularity applied after orienting the shores suitably.

The three edges of a nontrivial 3-cut have distinct ends on either side.
Moving a common end across the cut would give a cut of size at most two.
Hence each of the two contractions is simple and cubic. Cuts lift, so
three-edge-connectivity persists. In a bipartite graph, subtracting the
degree sums of the two color classes on one shore shows that the
difference between their numbers of outgoing edges is a multiple of
three. All three therefore leave from the same color class, and either
contraction preserves bipartiteness.

Since the 3-cuts are laminar, every other nontrivial 3-cut survives in
one of the two pieces. Conversely a nontrivial 3-cut of a piece lifts to
one of $G$. The resulting factors are consequently independent of the
order of splitting, up to isomorphism. They are cyclically
four-edge-connected, meaning that no cut of fewer than four edges
separates two cycles. There are only $O(|V|)$ factors.

\begin{lemma}\label{lem:split}
An avoiding law exists on $G$ if and only if one exists on each factor.
Given the factor laws explicitly, a law on $G$ can be constructed in
polynomial time.
\end{lemma}

\begin{proof}
A perfect matching meets any 3-cut in an odd number of edges, by counting
matched vertices on one shore. Under the marginal condition the mean is
one. Thus every support matching takes exactly one of the three edges,
each with probability $1/3$. Restricting it across a contraction gives a
perfect matching. Since expanding a contracted vertex can only enlarge
a shore, every nontrivial 4-cut of a factor lifts to a nontrivial 4-cut.
This proves necessity.

Conversely, couple the factor laws across each 3-cut according to the
single selected edge. The list procedure in Section~\ref{sec:a2} preserves
the marginals and adds support sizes. In the resulting law every 3-cut,
including cuts other than the one just used for gluing, is met exactly
once. A 4-cut crossing no splitting cut descends through successive
contractions to one factor, where it is either trivial or avoided by
hypothesis.

It remains to rule out saturation of a 4-cut $\delta(S)$ crossing a
3-cut $\delta(A)$. Write
\[
 a=S\cap A,\qquad b=S\setminus A,\qquad c=A\setminus S,\qquad
 d=V\setminus(S\cup A).
\]
Complement $S$ if necessary so that $a,b$ have odd size and $c,d$ have
even size. Write $\partial x=|\delta(x)|$ for these regions and $e(x,y)$
for the number of edges between two of them. Counting the cut edges gives
\[
 \partial a+\partial d=7-2e(b,c),\qquad
 \partial b+\partial c=7-2e(a,d).
\]
In each sum the odd region contributes at least three and the even region
at least four. Both bounds are tight, and both diagonal edge counts vanish.
Using $\partial a=\partial b=3$, $\partial c=\partial d=4$ and
$e(a,b)+e(c,d)=3$ yields
\[
           \bigl(e(a,b),e(a,c),e(b,d),e(c,d)\bigr)=(1,2,2,2).
\]
Saturation of $\delta(S)$ would take both $a$--$c$ edges. They belong
to the 3-cut $\delta(a)$, which takes exactly one. This contradiction
finishes the gluing argument.
\end{proof}

The factor condition genuinely extends global laminarity. If $|V|\ge8$
and a nontrivial 3-cut exists, choose its larger shore $A$, of size at
least five. For each of its three distinct attachment vertices $y$,
the set $A\setminus\{y\}$ has boundary four. Both shores have size at
least four, and these three sets cross pairwise.

\subsection{Packing trees after contraction}

\begin{proof}[Proof of Theorem U$^+$]
Apply Theorem A2 to the nontrivial 4-cuts of each factor, and use
Lemma~\ref{lem:split}. For an outcome $P$ let $F=E\setminus P$.
Contract every cycle of $F$, discard loops, and retain parallel edges
with their labels. Every cut of $G/F$ lifts to a cut contained in $P$.
It therefore has size at least five. If $G$ is bipartite, each cycle
of $F$ has even length. Each lifted shore then has even order and its
cut has even size, hence size at least six. This is the contraction
observation of Haddadan, Newman and Ravi~\cite{hnr}.

Put $k=5$ in general and $k=6$ in the bipartite case. If $G/F$ has one
vertex use the empty tree. Otherwise a partition into $r\ge2$ parts
has at least $kr/2$ crossing edges, by summing boundary sizes. Double
every edge of $G/F$ temporarily. Each partition now has at least
$kr\ge k(r-1)$ crossing edges, so the Nash-Williams--Tutte packing
theorem~\cite{nw,tutte} gives $k$ edge-disjoint spanning trees.
Project a uniformly chosen one back to $G/F$. Each original edge has
conditional inclusion probability at most $2/k$.

Lift the tree to its original labels and add two copies to $F$. The
result is connected, spanning and even. An edge pays once with probability
$2/3$. Only in the remaining third can it be doubled. Thus
\[
 \mathbb E\,m_T(e)\ \le\ \frac23+\frac13\cdot2\cdot\frac2k
       =\begin{cases}
            14/15 & (k=5),\\
            8/9 & (k=6).
         \end{cases}
\]
All required cuts can be listed by deleting triples or quadruples of
edges and checking the resulting shores. The doubled graph has polynomial
size and the packing can be found by graphic matroid union. One can
equivalently compute a fractional spanning-tree packing by the matroid
polytope algorithms of Cunningham~\cite{cunningham} and the decomposition
method of~\cite{gls}. With the doubled graph each matching gives at most
six tours. All operations are deterministic, since the output lists the
distribution explicitly.
\end{proof}

\subsection{Non-Hamiltonian graphs of unbounded order}\label{sec:horton}

\begin{prop}
For every integer $j\ge0$, the class $\UU$ contains a non-Hamiltonian
bipartite graph on $96+4j$ vertices.
\end{prop}

\begin{proof}
Start with Horton's 96-vertex graph~\cite{bm}. We give the finite checks
for the labelled copy in the certificate file. Vertices $93,94,95$ form
an independent set. The other vertices are three blocks of order 31,
numbered consecutively from zero. Each block sends one edge to each
of the three remaining vertices. The graph is simple, cubic, bipartite
and three-edge-connected. The only nontrivial 3-cuts are the boundaries
of the blocks. The factor orders and corresponding numbers of nontrivial
4-cuts are
\[
                        (6,0),\quad(32,1),\quad(32,1),\quad(32,1).
\]
Thus all factors satisfy the hypothesis, even though the original graph
has 21 nontrivial 4-cuts. The supplied cover uses 108 tours and has
maximum load $13/15$.

For clarity, the non-Hamiltonicity check is local too. A Hamilton cycle
must cross each block boundary twice. Its restriction to that block must
be a spanning path between the corresponding two attachment vertices.
For each block the possible pairs of outside neighbors are exactly
$\{93,94\}$ and $\{94,95\}$. This is checked by extending a simple path
one unused neighbor at a time, accepting the target only after the last
vertex has been used. All three paths would require an edge at vertex
$94$, exceeding its degree in a cycle.

Now replace any vertex $v$ by $K_{3,3}-u$, joining its three degree-two
vertices bijectively to the former neighbors of $v$. The new attachments
can all receive the color of $v$. The operation preserves simplicity
and cubicity. To see three-edge-connectivity, consider a cut splitting
both sides of the new join. Each side with its old vertex removed is
bridgeless and connected, since a cut of size at most one there could
be extended to a cut of size at most two by placing the removed vertex
on the side with more of its neighbors. Splitting both sides therefore
costs at least four edges. All other cuts lift from one of the two
original graphs or are the join itself.

Splitting the new 3-cut recovers the old graph and one extra $K_{3,3}$
factor. A Hamilton cycle would cross twice and contract to a Hamilton
cycle of the old graph. Each replacement adds four vertices, so iteration
proves the claim.
\end{proof}

\section{Two obstructions to uniformity}\label{sec:examples}

For edge weights $w$ write $w(X)=\sum_{e\in X}w_e$. Every matching
law with marginals $1/3$ satisfies $\mathbb E\,w(P)=w(E)/3$.
A Farkas certificate against an avoiding law is therefore a vector with
\begin{equation}\label{eq:farkas}
          \max_{P\ {\rm avoiding}} w(P)<w(E)/3.
\end{equation}
Here the maximum runs over perfect matchings avoiding all the prescribed
cuts. These certificates concern the matching law. The same graphs
admit excellent tour covers.

\subsection{Eight vertices}

Take the Wagner graph, an 8-cycle in order $0,\ldots,7$ with the four
opposite chords $i(i+4)$, $0\le i<4$. The shores $\{0,1,4,5\}$ and
$\{1,2,5,6\}$ cross. Their boundaries are the two alternating perfect
matchings of the rim. They are the only nontrivial 4-cuts, since such a
shore must span four edges on four vertices and the only squares are
the ones formed by consecutive pairs of opposite chords, up to complement.

A matching with no chord saturates one of the two cuts. A matching
with one chord is impossible, since removing its ends leaves two odd
paths on the rim. Hence every avoiding matching uses at least two chords,
whereas uniform marginals require a mean of $4/3$. Equivalently, give
each rim edge weight $1$ and each chord weight $-1$. The five avoiding
matchings have weights $0,0,0,0,-4$, giving $0<4/3$
in~\eqref{eq:farkas}.

The word \emph{uniform} is essential. The four chords form a perfect
matching that avoids both cuts, so an avoiding matching exists and only the
marginal condition fails. The failure can be measured. If a uniform law
saturates one of the two cuts with total probability $s$, its mean number
of chords is at least $2(1-s)$, so $s\ge1/3$. Equality holds when each of
the six perfect matchings other than the four chords has probability $1/6$.
No smaller simple three-edge-connected cubic graph
has a nontrivial 4-cut at all.

\subsection{Fourteen vertices in the bipartite case}

Consider the bipartite graph with graph6 string
\verb|M???FBObBCDOD_F??|. The following array specifies both the graph
and an integer separating vector. Each column lists a right vertex $v$,
its neighbors on the left and the weights of those three edges in the
same order.
\[
\begin{array}{c|rrrrrrr}
v&7&8&9&10&11&12&13\\ \hline
N(v)&(0,1,2)&(0,1,3)&(0,4,5)&(1,2,6)&(2,4,6)&(3,5,6)&(3,4,5)\\
w&(1,-1,0)&(0,1,1)&(1,-1,1)&(0,-1,1)&(1,1,0)&(-1,1,1)&(1,1,-1)
\end{array}
\]
The graph is three-edge-connected with no nontrivial 3-cut. To check
this, inspect the $2^{13}-1$ nonempty shores omitting vertex 13. In
each column count the neighbors whose membership in the shore differs
from that of $v$, then sum the seven counts. There are
eight nontrivial 4-cuts and 27 perfect matchings, of which
16 avoid all eight cuts. A direct check is
to choose a neighbor in each column, rejecting a repeated neighbor.
For each resulting permutation delete its matching and test whether
any of the eight cut boundaries has disappeared. The weight enumerator
of the surviving permutations is
\[
          \sum_{P\ {\rm avoiding}} z^{w(P)}
          =z^{-5}+z^{-3}+2z^{-2}+2z^{-1}+2z+8z^2.
\]
Thus the maximum is $2$, while $w(E)/3=7/3$. The archive also gives a
seven-cut subfamily with a second separation $5/2<8/3$.
By Lemma~\ref{lem:split}, retaining either obstruction as a factor
produces arbitrarily large failures of the matching condition.

\subsection{What the tour optimum says}

Let $\alpha^*(G)$ be the minimum possible maximum load of a tour
distribution. The exact values for the two examples are
\[
      \alpha^*(\text{Wagner})=11/16,\qquad
      \alpha^*(\text{bipartite example})=60/89 .
\]
Both graphs are Hamiltonian. In particular the second example separates
the proposed matching condition from the desired $8/9$ cover by a wide
margin.

For each equality the certificate gives a rational tour distribution
attaining the stated value and nonnegative edge prices $y$ summing to
one. Every distribution has maximum load at least its expected price,
which is at least the cheapest tour price. That last minimum is finite
to check despite the unbounded multiplicities allowed in a tour.

Indeed, let $Z$ be the set of edges of odd multiplicity. It is an even
subgraph, possibly with isolated vertices. The remaining multiplicities
are twice a multiset connecting the components of $Z$. With nonnegative
prices the cheapest choice doubles a minimum spanning tree on the
contracted graph. Conversely this always gives a tour, so the minimum is
\[
        \min_{Z\ {\rm even}}\{y(Z)+2\,\operatorname{mst}_y(G/Z)\}.
\]
The verifier enumerates all $2^{|E|-|V|+1}$ even subgraphs and evaluates
each tree by Kruskal's algorithm. The dual minimum equals the displayed
load in each case. Restricting $Z$ to spanning 2-factors gives the
larger optima $3/4$ and $15/22$, respectively.

\subsection{The census through sixteen vertices}

Table~\ref{tab:census} covers simple three-edge-connected cubic graphs
up to isomorphism. The input lists were generated with
\texttt{geng} from nauty~\cite{nauty}, using connected cubic graphs
before the edge-connectivity test. Among the bipartite graphs there
is no failure below order fourteen, and the example above is the only
one at that order. At order sixteen, $29$ of the $31$ bipartite graphs
admit the law although only eight satisfy the factor condition.

\begin{table}[!ht]
\centering\small
\caption{Global laminarity ($L$), factorwise laminarity ($\UU$), and
existence of the avoiding law. Load is the largest certified maximum
load among graphs in $\UU$ in that row. A dash denotes an empty class.}
\label{tab:census}
\medskip
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
$n$&Bipartite&Total&$L$&$\UU$&Law&Failure&Load\\
\midrule
4&No&1&1&1&1&0&$2/3$\\
6&No&1&1&1&1&0&$2/3$\\
6&Yes&1&1&1&1&0&$2/3$\\
\addlinespace
8&No&3&0&2&2&1&$2/3$\\
8&Yes&1&0&0&1&0&---\\
10&No&12&2&8&10&2&$8/9$\\
10&Yes&2&0&1&2&0&$2/3$\\
\addlinespace
12&No&53&7&29&42&11&$8/9$\\
12&Yes&4&1&1&4&0&$5/6$\\
14&No&330&45&174&266&64&$8/9$\\
14&Yes&11&3&5&10&1&$5/6$\\
\addlinespace
16&No&2797&360&1418&2272&525&$8/9$\\
16&Yes&31&7&8&29&2&$5/6$\\
\bottomrule
\end{tabular}
\end{table}

\lead{Verification.}
The accompanying \texttt{verify\_all.sh} uses Python 3.10 or later and
only the standard library. It tests every supplied graph, enumerating one
shore per cut by Gray code. Each positive record supplies matching
probabilities or a tour list from which they can be recovered. Each
negative record supplies a separator checked against every avoiding
perfect matching. The program recomputes the factor condition and tests
tour connectivity, parity and loads with exact arithmetic.

For the larger examples, including Horton, the verifier labels each edge
by its incidences with a fundamental cycle basis. A set of edges is a cut
exactly when the sum of its labels over $\mathbb F_2$ vanishes. Comparing
single labels and sums of pairs therefore lists all cuts of size at most
four without enumerating all vertex subsets. The verifier checks finite
witnesses. The polynomial running time in Theorem A2 belongs to the
construction proved in Section~\ref{sec:algorithm}.

\lead{Formal proof of the Wagner obstruction.}
The folder \texttt{lean/} contains a Lean~4 proof, checked with Lean 4.37.0
and Mathlib, that no uniform law on perfect matchings of the Wagner graph
avoids both cuts. The theorem is \texttt{no\_uniform\_law} in the module
\texttt{CrownJewels.Wagner}. The theorems \texttt{uniform\_law\_mass} and
\texttt{uniform\_law\_mass\_sharp} give the bound $s\ge1/3$ and its sharpness.
The proof has no \texttt{sorry}, uses only Lean's three standard axioms and
passes a replay by \texttt{leanchecker}. No other result in this
note has been formalized.

\lead{A remaining question.}
Which cyclically four-edge-connected cubic graphs admit an avoiding law?
Lemma~\ref{lem:split} reduces the general question to these graphs.
Even a negative answer for a particular graph leaves room to choose
trees more carefully when some matching outcomes saturate a 4-cut.
The $8/9$ question for all three-edge-connected cubic graphs remains open.

\lead{Author's note.}
AI systems, working under the author's direction, developed and drafted most
of the mathematical arguments, wrote the programs and prepared the text. The
author chose the problem, decided what to present and takes full
responsibility for the content. The note has not had human peer review.
Archive: \href{https://doi.org/10.5281/zenodo.25736463}{doi:10.5281/zenodo.25736463};
code: \href{https://github.com/jameskurz-personal/uniform-tour-covers}{github.com/jameskurz-personal/uniform-tour-covers}.

\par\begingroup
\small\raggedright
\let\noteitem\bibitem
\renewcommand{\bibitem}{\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\noteitem}
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}